\documentclass[aps,prl,10pt,floatfix,twocolumn,superscriptaddress,longbibliography]{revtex4-2}

\usepackage{lmodern}\usepackage{graphicx,booktabs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hypertexnames=false]{hyperref}

\definecolor{apsblue}{RGB}{24,58,108}

\hypersetup{
  colorlinks=true,
  linkcolor=apsblue,
  citecolor=apsblue,
  urlcolor=apsblue,
  pdftitle={Weak-Coupling Kinetic Limit of the 3D Spin-1/2 Hubbard Model: Early Spin Pulses, Many-Body Obstructions, and Closure Criteria},
  pdfauthor={Jiaxu Wen}
}

\usepackage{adjustbox}
\newcommand{\mathscr}[1]{\mathcal{#1}}

\DeclareMathOperator{\Tr}{Tr}

\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother

\title{Weak-Coupling Kinetic Limit of the 3D Spin-1/2 Hubbard Model: Early Spin Pulses, Many-Body Obstructions, and Closure Criteria}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{31 December 2026; version 1.3.0}

\begin{abstract}
Can the homogeneous Hubbard--Boltzmann equation describe a spin current before collisions have appreciably changed the occupation? On the simple cubic lattice a smooth quasifree counterflow with zero total spin develops an order-one pulse at physical time $t\sim 3\log(1/\lambda)/(2\gamma_*\lambda)$, where $\lambda$ is the repulsion and $\gamma_*$ the fastest growing transverse rate in units of $\lambda$. A noncollinear preparation retains a velocity-dependent phase after the populations return. Phase curvature generates any prescribed finite number of recurrences. These pulses exclude uniform kinetic convergence from time zero, yet all occur at $\lambda^2t\to0$. At fixed kinetic times we prove convergence of the linear response about any constant interior occupation, including principal-value spin rotation, and an all-time bound for zero-production states. For general smooth data we extract the nonlinear collision operator and give an equivalent signed-current criterion. We identify the correlations required for agreement on positive time intervals. The general fixed-positive-time limit remains open.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}
\section{Three time scales and one observable}
A homogeneous gas can have zero total spin while carrying a spin current. A closure based on collisions predicts a change of order $\lambda^2 t$ at early times. A transverse particle--hole fluctuation can instead grow on the faster clock $s=\lambda t$. We ask when this growth affects an observable that probes only the one-particle matrix. We use the matrix kinetic equation of Refs.~\cite{F,LMS} and the weak-coupling question described in Ref.~\cite{L}. Our comparison concerns equal-time occupations in three dimensions.

On a periodic cube of $V$ sites take
\begin{equation}
\begin{aligned}
 H&=K+\lambda D, &D&=\sum_x n_{x\uparrow}n_{x\downarrow},\\
 K&=\sum_{p,a} e(p)c^\dagger_{pa}c_{pa}, & e(p)&=-2\sum_{j=1}^3\cos p_j .
\end{aligned}
\end{equation}
The hopping sets the energy unit. Integrals on $(-\pi,\pi]^3$ use probability Haar measure. At fixed $\lambda>0$ take the thermodynamic limit at each finite physical time first~\cite{NSY}. Start with a translation- and gauge-invariant quasifree state of fixed smooth Hermitian symbol $0<W_0(p)<I$. Define $R=\int W_0$ and use the creation index first, $W^{\rm lab}_{ab}=\langle c^\dagger_{pa}c_{pb}\rangle_t$. Total spin conservation removes the uniform precession exactly:
\begin{equation}\label{frame}
 U_\lambda(\tau)=e^{i\tau R/\lambda}W^{\rm lab}(\tau/\lambda^2)e^{-i\tau R/\lambda},\qquad \tau=\lambda^2t .
\end{equation}
Then $\int U_\lambda=R$. Write $(J,W)=\int\Tr(JW)\,dp$. For a fixed smooth Hermitian $J$ and prescribed $\tau>0$ the proposed limit is
\begin{equation}\label{target}
 D_{\lambda,J}(\tau)=(J,U_\lambda(\tau)-\Phi_\tau(W_0))\longrightarrow0
\end{equation}
as $\lambda\downarrow0$, where $\Phi$ is the full Hubbard--Boltzmann (HB) flow. A test that depends on the coupling would address a different question. In particular, a moving observation time can disprove uniform convergence without deciding Eq.~\eqref{target}.

The Supplement gives the derivations in fifteen numbered studies. Table~\ref{map} locates the main implications. Momenta given in cycles are converted to angles by multiplying by $2\pi$. To reverse the hopping sign, translate momenta, initial data and tests together by $(\pi,\pi,\pi)$. To exchange spin-index conventions, transpose both symbol and test; conjugations then reverse order.

\begin{table*}[t]
\caption{\label{map}Which comparison is controlled? Numbers S01--S15 refer to the linked sections of the Supplement. Equation numbers within those studies are local.}
\begin{ruledtabular}
\begin{tabular}{p{.23\textwidth}p{.48\textwidth}p{.21\textwidth}}
Preparation or diagnostic & Conclusion and order of limits & Proof location \\\hline
Constant $P+hA$ & Differentiate at zero before weak coupling; uniform on compact kinetic intervals. & S01, Theorem 1 \\
Fermi--Dirac matrix & Uniform in physical time; see also Appendix~\ref{entropy}. & S01, Sec.~11; S02, Sec.~6; S04, Sec.~8 \\
Smooth interior symbol & Initial collision slope when $1\ll t\ll\lambda^{-1}$; fixed-time criterion for every test. & S02, Secs.~4--5; S03, Secs.~3--6 \\
Connected currents & Backward return bound, local covariance correction and the sixth-cumulant loss term. & S04--S06 \\
Collinear counterflow & An order-one pulse at $\tau\to0$ disproves uniform convergence from zero. & S07, Secs.~4, 8--14 \\
Transverse tag & Phase imprint, pressure test, repeated passage for fixed count and a second-pulse construction. & S08--S10 \\
Post-pulse spin & A signed recovery requirement and the failure of axial monotonicity in three dimensions. & S11--S12 \\
Spin and charge currents & Necessary slice-norm growth, pair compensation, orbit correlations and local state separation. & S02, Sec.~9; S13--S15 \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\section{The collision law and the regimes of agreement}
Put $W_j=W(p_j)$, $\bar W_j=I-W_j$, $M(A)=I\Tr A-A$, $b(A,B)=\Tr[A M(B)]$, and
\begin{align*}
 G&=\tfrac12 b(W_3,W_4)M(\bar W_2),\\
 S&=G+\tfrac12 b(\bar W_3,\bar W_4)M(W_2).
\end{align*}
Write $d\mu=\prod_{j=1}^4 dp_j\,\delta_{\mathbb T^3}(p_1+p_2-p_3-p_4)$ and $\Delta=e_1+e_2-e_3-e_4$. Symmetrizing the outgoing spin labels in Ref.~\cite{F} gives $\partial_\tau(J,W)=C_J(W)$ with
\begin{equation}\label{HB}
\begin{aligned}
 C_J(W)=\int d\mu\,\Tr J_1\Big(&\pi\delta(\Delta)[2G-\{W_1,S\}]\\
 &+i\,\mathrm{pv}\frac{1}{\Delta}[S,W_1]\Big).
\end{aligned}
\end{equation}
The commutator is sensitive to matrix order even after the uniform rotation. Existence and uniqueness on the Pauli set $0\le W\le I$ use Theorems 2.2--2.4 and Appendix A of Ref.~\cite{LMS}; both terms scale inversely with the hopping. We discuss three distinct comparisons.

\paragraph{Tangent flow.} For any constant $0<P<I$, smooth Hermitian direction $A$ and finite $T$, S01 gives
\begin{equation}
\lim_{\lambda\downarrow0}\sup_{0\le\tau\le T}
\left|\partial_h D_{\lambda,J}(\tau;P+hA)\big|_{h=0}\right|=0 .
\end{equation}
The derivative includes the dependence of the frame~\eqref{frame} on $h$. For eigenvalues $p_u,p_d$ set $r_a=p_a(1-p_a)$. The transverse principal-value coefficient is proportional to $r_u-r_d$, which is nonzero when $p_u\ne p_d$ and $p_u+p_d\ne1$. In the Wick decomposition about the stationary product state, returns from higher degrees must be summed before the quadratic generator emerges. S01, Secs.~7--10, control these returns by distinguishing overlapping and disjoint triples of leaves and damping the high-degree tail. In the neutral fluctuation space the surviving slow quadratic directions are constant matrices and kinetic energy. Other quadratic tests transfer positive squared norm to higher sectors at every positive kinetic time. A four-field family with fluctuation norm $O(m^{-1/2})$ and fixed mean shift $h^2$ explains why the derivative estimate alone cannot control finite perturbations.

\paragraph{Stationary kinetic data.} Define $J_0=\log[(I-W_0)W_0^{-1}]$ and $\gamma=C_{J_0}(W_0)$. The conservative commutator contributes zero by cyclicity. The singlet collision weights in S04, Eq.~(41), give $\gamma\ge0$. Equality forces
\begin{equation}\label{FD}
 W_0=F=(I+\exp[\beta e(p)I-A])^{-1}
\end{equation}
with real $\beta$ and constant Hermitian $A$ (S04, Corollary 4). Then $\Phi_\tau(F)=F$. Appendix~\ref{entropy} gives the bound
\begin{equation}\label{tight}
 \sup_{\tau\ge0}\|U_\lambda(\tau)-F\|_{L^2(\mathrm{HS})}\le |\beta|\lambda/2 .
\end{equation}
For arbitrary allowed data a constant spin test is exact, and a test $e(p)I$ has error at most $\lambda$, by conservation of total energy and $0\le D\le V$.

\paragraph{Growing physical times.} Replace $\pi\delta(\Delta)$ and $\mathrm{pv}(1/\Delta)$ in Eq.~\eqref{HB} by $\cos(u\Delta)$ and $\sin(u\Delta)$ to define $K_J(u,W)$. For smooth initial data S02, Theorem 2, bounds the difference between $(J,U_\lambda(\lambda^2 t)-W_0)$ and
$\lambda^2\int_0^t(t-u)K_J(u,W_0)\,du$ by $C_J\lambda^3 t^2e^{C\lambda t}$. Thus
\begin{equation}
\frac{(J,U_\lambda(\lambda^2t)-W_0)}{\lambda^2t}\to C_J(W_0)
\quad(t\to\infty,\ \lambda t\to0).
\end{equation}
This recovers the principal-value rotation already in the initial slope; S02, Sec.~5, gives a noncollinear test with a strictly negative contribution.

\section{A spin pulse before the collision time}
\subsection{Fluctuations select a macroscopic response}
Take $W_0=(I+m\sigma_z)/2$ with $m(p)=a\sin^{2l+1}p_1$, $0<a<1$ and $l$ sufficiently large and fixed. The mean spin vanishes by oddness. In this section we use the annihilation index first as in S07--S12. The mean matrix is scalar, so the frame drops out. At transfer $q=\lambda k$ the limiting transverse denominator is
\begin{equation}
 D(z,k)=1+i\int\frac{m(p)}{z+2ik\cdot\sin p}\,dp .
\end{equation}
Among growing roots for this polarization, the maximal real part is achieved by a simple real root $\gamma_*>0$ at $k_*=(\kappa,0,0)$ with $\kappa<0$ (S07, Sec.~4). Let $v=2\kappa\sin p_1$, $w=(\gamma_*^2+v^2)^{-1}$ and $B$ be a small ball around $k_*$. For the corresponding finite-coupling root of S07, Eq.~(2), fix the pulse origin by
\begin{equation}
 1=\lambda^3\int_B e^{2\gamma_\lambda(k)S_\lambda}\frac{d^3k}{(2\pi)^3} .
\end{equation}
The nondegenerate maximum supplies a factor $S_\lambda^{-3/2}$ in the integral after removing the exponential. Hence
\begin{equation}
 S_\lambda=\frac{3}{2\gamma_*}\log\frac1\lambda+
 \frac{3}{4\gamma_*}\log\log\frac1\lambda+O(1) .
\end{equation}
For every fixed offset $h$, S07, Eq.~(37), gives the following $L^1(dp)$ limit at $s=S_\lambda+h$:
\begin{align}
 W_{\rm pulse}(p,h)&=W_0(p)-m(p)w(p)\sigma_z\,\mathbb E|a_h|^2,\label{pulse}\\
 a_h&=\frac{Z e^{\gamma_*h}}{1+|Z|^2 e^{2\gamma_*h}/(4\gamma_*^2)} .\nonumber
\end{align}
Here $Z$ is centered circular complex Gaussian with variance $c_*=\int w[(1+m)/2]^2dp/|\partial_zD(\gamma_*,k_*)|^2$. The seed law comes from the initial quantum fluctuations. The microscopic step is to control both the density per transfer of the growing band and the accumulated field error. The Wick-polynomial comparison of S07, Secs.~6--9 and 12--14, matches the incoming fluctuations, then propagates through the pulse using the canonical anticommutation relations to cancel first-order occupation errors. The hyperbolic-secant form has a counterpart in pairing dynamics~\cite{Bar,Yuz}; here the unstable mode carries spin and nonzero momentum.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{assets/Pulse.pdf}
\caption{\label{fig:pulse}A pulse and the phase it leaves behind. (a) Normalized intensity in Eq.~\eqref{pulse} at $z=\gamma_*h+\log(\sqrt{c_*}/(2\gamma_*))$. The solid curve integrates $\mathrm{sech}^2(z+\tfrac12\log X)$ over the unit-mean exponential law of $X=|Z|^2/c_*$; the dashed curve fixes $X=1$. (b) Real (solid) and imaginary (dashed) parts of the coherence multiplier in Eq.~\eqref{phase}, plotted as a function of detuning. (c) Limiting readings of the single smooth probe of S11, Eq.~(4), at the initial state and subsequent exits. These are fixed-passage limits, not samples at fixed positive kinetic times.}
\end{figure*}
For $J=m\sigma_z$ the limiting discrepancy is $-2\mathbb E|a_h|^2\int m^2w\,dp<0$, since the HB solution is continuous at zero. This rules out uniform convergence on every $[0,\tau_0]$, $\tau_0>0$. The populations return as $h\to+\infty$ after weak coupling. Neither of these limits sets $h=\tau/\lambda-S_\lambda$ for a fixed $\tau>0$.

\subsection{The outgoing phase and a signed test}
The noncollinear preparation adds the upper off-diagonal entry $bf/2$, $f=\cos p_2+i\cos p_3$, with $a^2+2b^2<1$. Its conditional mean at fixed sines vanishes. The diagonal exit of the pulse rotation in S07, Eq.~(38), acts on this coherence by
\begin{equation}\label{phase}
 r^2=\left(\frac{v-i\gamma_*}{v+i\gamma_*}\right)^2
 =e^{i\theta},\qquad \theta=4\arctan(v/\gamma_*) .
\end{equation}
The random onset cancels from this phase. Set $a=b=1/2$ for the recurrence experiment. Denote by $W^{[j]}$ the symbol with upper coherence $bf r^{2j}/2$ and unchanged populations. Only $W^{[0]}$ is prepared. The growing band has width of order $S_\lambda^{-1/2}$; curvature regenerates a seed of order $S_\lambda^{-1}$. S09, Secs.~3--8, propagate the same random envelope through any prescribed finite number of passages. With the limiting-root normalization of S09 the passage times are centered at
\begin{equation}
 s_n=S_\lambda+(n-1)\gamma_*^{-1}\log S_\lambda .
\end{equation}
S10 gives a separate two-passage argument using negative-Sobolev estimates. The count is fixed before weak coupling. The corresponding integrated activity can diverge in the ordered limit of S09, Sec.~8, while $\lambda s_n\to0$ for each $n$.

Figure~\ref{fig:pulse} connects this phase to one observable. Since $2|\kappa|/\gamma_*>1$, a single monotone branch of $\theta$ covers $[-\pi,\pi]$ with room for a smooth cutoff. Pulling back a smoothed uniform weight and retaining the zeroth and first harmonics gives a fixed smooth test with
\begin{equation}
 (J,W^{[j]})=\mathbf 1_{j=0}+\tfrac12\mathbf 1_{j=1}\quad (j\ge0).
\end{equation}
A quasifree restart matching the first outgoing two-point function keeps the half reading through the next passage, whereas the actual trajectory reaches zero. Agreement on $[T,2T]$ would require a net post-train recovery $1+O_J(T)+o(1)$ in the signed remainder (S11, Eq.~(30)).
\section{A criterion on the kinetic interval}\label{criterion}
Return to the convention of Eq.~\eqref{frame}. For $B_J=d\Gamma(J^T)$ let $D'=D-d\Gamma((\Tr R)I-R^T)$, $\mathcal L A=i[D',A]$, and $F_J(u)=\mathcal L\alpha_u^K\mathcal L B_J$, where $\alpha^K$ denotes the free Heisenberg evolution. At physical time $r$ in the rotating frame compare the exact state $\rho_r$ with the quasifree state $G_r$ having its instantaneous covariance. Define
\begin{equation}\label{residual}
\begin{aligned}
 E_J(r,u)&=\lim_{V\to\infty}V^{-1}(\rho_r-G_r)(F_J(u)),\\
 \mathcal R_{\lambda,J}(\tau)&=\lambda^2\int_0^t dr\int_0^{t-r}du\,E_J(r,u),\quad t=\tau/\lambda^2 .
\end{aligned}
\end{equation}
The degree-eight parts of a commutator of two quartics cancel. Matching the covariance therefore leaves fourth and sixth cumulants and products of a fourth cumulant with a two-point function. For $0\le\tau\le T$, S02, Eqs.~(8)--(11), give
\begin{equation}\label{closure}
\begin{aligned}
 (J,U_\lambda(\tau)-W_0)&=\int_0^\tau C_J(U_\lambda(\sigma))\,d\sigma\\
 &\quad+\mathcal R_{\lambda,J}(\tau)+O_{J,T}\!\left(\lambda\sqrt{\log(2/\lambda)}\right).
\end{aligned}
\end{equation}
For fixed preparation, Eq.~\eqref{target} for all smooth tests and all fixed $\tau>0$ is equivalent to $\mathcal R_{\lambda,J}(\tau)\to0$ for the same tests and times. Appendix~\ref{compact} spells out the compactness step. Only the frozen quasifree part of the time triangle is extended to infinite lag. A fixed-lag estimate on the remainder would not control the integral.

\paragraph{Resonance filtering.} S03, Sec.~6, uses a free-energy filter of duration $\lambda^{-2/5}$ to reduce the remainder to a near-shell four-field term and virtual off-shell terms with four or six fields, up to $O(\lambda^{1/5})$. Under the additional full-momentum norm hypothesis $B=O(\lambda^{-\beta})$ of S02, Sec.~8, $\beta<1/8$, the criterion reduces to cancellation of a signed six-field integral in $|\Delta|\le\lambda^{1/6}$. The double-resonance profile there illustrates why bounding its absolute size loses the relevant sign.

\paragraph{Which loss term?} An alternative derivation in S06 splits the two-time force correlation by contraction pattern. Freezing the three cross-contractions gives the gain but leaves the loss acting on $W_0$. A derivative on a late leg of the sixth cumulant contracts two inserted legs into the remaining late pair; the surviving leg returns to the earlier triple. In the notation of S06, Sec.~3, its integral supplies
\[
 -\int_0^t (U_v-W_0)S_0(U_v,t-v)\,dv,
\]
where $U_v$ here is indexed by physical time. This updates the ordinary loss to the current occupation, with the principal-value rotation of Eq.~\eqref{HB}. The integrated error in this representation is $O_{J,T}(\sqrt\lambda\log(2/\lambda))$ (S06, Sec.~4). In the noncollinear patch experiment of S06, Secs.~6--8, both parts of a putative long-lag signal cancel against the return. The subtraction must precede a test for anomalous memory.

\paragraph{Lag direction.} For every $\gamma>0$, S04, Theorem 2, bounds a backward reading of the connected current. Use the weight $1-s/T$ on $[0,T]$ and the lag combination $2F(-U)-F(-2U)$ defined there, with $F$ the weighted free-lag current divided by the coupling. For sufficiently small fixed $T$ its iterated lower limit, first $\lambda\downarrow0$ and then $U\to\infty$, is at least $\gamma T/4$. Reversing those limits gives zero. The corresponding weighted four-point norm diverges in each fixed resonance band (S04, Eq.~(39)). S03, Secs.~8--9, gives a spatial cumulant obstruction and a fixed-window alternative between a discrepancy and a signed current in a band of order $\sqrt\tau$.

\paragraph{Resolving the local covariance.} The two-scale description in S05 removes the intermediate shell between transfers of order $\lambda$ and the lattice scale. A staggered change of variables gives the same real free kernel for four Nambu components. On boxes of side $\lfloor\lambda^{-3/4}\rfloor$ the six-field contraction can be truncated with an error of order $\lambda^{1/16384}$ in the estimate of S05, Sec.~3. A law $\mu_{\lambda,u}$ of local covariances remains. In the notation of S05, Eq.~(39), the equivalent criterion is
\begin{equation}
\begin{aligned}
 &\mathcal I^+_\lambda([0,\tau])+\int_0^\tau\!du\,\bigg[\int C_J^+(G)\,d\mu_{\lambda,u}(G)\\[-2pt]
 &\hspace{32mm} -C_J^+(G_{W_\lambda(u)})\bigg]\longrightarrow0 .
\end{aligned}
\end{equation}
The first term measures a forward current; the bracket compares collisions averaged over local covariances with collisions of the mean. A bimodal example in S05, Sec.~8, is stationary under fast Vlasov transport but retains this correction. The backward signal survives removal of all three soft channels. The even-lag filter of Sec.~9 gives a current-or-discrepancy alternative on $[T,2T]$.

\section{What agreement at positive times would cost}
\subsection{Different current preparations}
For $m=a\sin p_1$ in the collinear preparation, S02, Theorem 4, forces power-law growth of a connected Fourier amplitude while one-body changes are still small. For the stronger conditional statement, let $m_j(\sigma,q)$ be one plus the full $L^2$ norm of the connected $j$-field amplitude and the maximum $L^2$ norm on slices where a proper nonempty even subset transfers $\pm q$. Suppose Eq.~\eqref{target} holds for every test and fixed positive time. For any closed interval $I_0$ of positive length in $(0,\sigma_*)$, with $\sigma_*>0$ sufficiently small, and $0\le\alpha<1$,
\begin{equation}
\inf_{Q\in\mathcal Q}\left(\|m_4\|_2+\|m_6\|_1+\lambda^\alpha\|m_8\|_1\right)\to\infty .
\end{equation}
The norms are over $I_0$ at $q=\lambda Q$, and $\mathcal Q$ is a fixed compact neighborhood of $(a/4)\mathbf e_1$. If the first two norms remain bounded along a sequence, then $\liminf\lambda\|m_8\|_1>0$ there (S02, Theorem 5). The slice restriction is essential.

A different counterflow, $m=\tanh(\sin p_1/2)$, gives a single-orbit test. Agreement with the HB spin reading almost everywhere on $[T,2T]$ forces the window-averaged transverse structure factor at each transfer in a specified three-dimensional band $\lambda K$ to be at least $cT^{-\nu}$ in the weak-coupling lower limit for small $T$. Pointwise agreement also requires a signed six-field compensation on a positive subinterval (S14, Secs.~1 and 6). Positive stationary second moments with zero torque exist at fixed lag cutoff; the size of the structure factor alone does not determine spin loss.

For the charge example use the positive hopping sign of S13 and S15 and $W_0=(1/2+\sin p_1/4)I$. The test is the scalar log odds. Agreement on a small positive window forces a signed six-field compensation near the pair momentum $(\pi,\pi,\pi)$, with $L^p$ cost of order at least $\lambda^{-1/p'}$ in the resolution of S13, Secs.~6--8, $1/p+1/p'=1$. Filtering over $\lceil\lambda^{-1/3}\rceil$ microscopic increments before taking absolute values gives a projected information cost at least $c\lambda^{-1/3}$ and specific entropy floor $c\lambda^{8/3}$ on the low-loss intervals of S15, Eq.~(3). This leaves room in the HB entropy budget. The bounded observable $\cos A(h)-\alpha_{h/\lambda}(\cos A(h))$ in S15, Eq.~(25), separates typical cubes of side $O(\lambda^{-1-\epsilon})$ in window-averaged trace norm from the closed convex hull of the specified near-initial quasifree marginals. A vanishing-weight exceptional component cannot account for this separation.

\subsection{A signed return after the pulse}
Three tests address a possible recovery without continuing a pulse expansion to $t=\tau/\lambda^2$. First, forward and backward trial states with small relative entropy density force a slope gap in the limiting tilted pressure if the kinetic comparison holds (S08, Sec.~3). The operator-potential argument in Sec.~4 places a joint lower bound on correlation, shift and crossing errors. Second, the RMS-to-entropy estimates of S09 and S10 bound the transverse RMS field on the $O(\sqrt\tau)$ scale under agreement at small fixed times. Third, after subtracting the return to one body, S06, Eq.~(44), gives a quantitative alternative for its specified input and test: for each sufficiently small fixed endpoint, either the discrepancy has absolute limsup at least $0.002$ or the signed cross-cut integral has limsup at most $-0.03$.

S12 asks how the phase can be undone. In the axial collisionless equation a contractive Cauchy propagator makes the energy above a velocity-Fourier level nonincreasing. Two nonparallel growing waves in three dimensions generate a fourth-order contribution to their difference mode with opposite flux. This invalidates a monotonicity argument for arbitrary directions. The microscopic estimate in S12, Secs.~5--7, instead constrains the simultaneous occupation of disjoint velocity bands.

\section{Conclusion}
The pulse provides a moving-time counterexample; the entropy and current tests give constraints at fixed times. A resolution of Eq.~\eqref{target} for general smooth data requires control of the signed feedback in Eq.~\eqref{residual}. In the tagged experiment it must account for the order-one recovery measured by a single fixed probe. Growth of higher moments and the existence of a backward memory signal are compatible with either sign of this feedback.

\begin{acknowledgments}
The \href{https://zenodo.org/records/25820387/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820387}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}
\appendix
\section{Centering the conserved spin count}\label{entropy}
We give a short refinement of the fluctuation estimate in S01, Sec.~11. S02, Eq.~(21), bounds the \emph{squared} norm by $|\beta|\lambda/2$. To obtain Eq.~\eqref{tight} for the norm itself, use a conserved count as a control variable.

Diagonalize $A$ in Eq.~\eqref{FD}. Let $p_d$ be the initial mean down-spin density, $N_u$ the up-spin number and $Y=D-p_d N_u$. At volume $V$, set $s=V^{-1}D_{\rm rel}(\rho_t\Vert\rho_0)$ and $d=V^{-1}(\langle D\rangle_t-\langle D\rangle_0)$. Conservation of entropy, energy and both spin counts gives
\[
 s=-\beta\lambda d,\qquad \langle Y\rangle_t=Vd .
\]
Indeed the initial spin fields are independent. Conditional on the occupied up-spin set $B$, $D$ is the down-spin count on $B$ with conditional mean $p_d|B|$. Its generating function is $\det[I+(e^u-1)F_{d,B}]$ for the compressed covariance $F_{d,B}$. Thus it has the law of a sum of $|B|$ independent Bernoulli variables. Each centered log moment is at most $u^2/8$ by the variance bound $1/4$ under tilting. Conditional centering gives
\[
 \log\langle e^{uY}\rangle_0\le Vu^2/8 .
\]
Measuring site occupations and applying the classical variational inequality yields $s\ge ud-u^2/8$ for all $u$, hence $s\ge2d^2$. Together the identities imply $s\le\beta^2\lambda^2/2$. The reference state is a product in momentum and spin. Subadditivity and binary relative entropy curvature at least four give $2V^{-1}\sum_p\Tr|U_\lambda-F|^2\le s$; spin symmetry keeps the symbol diagonal. At each finite time take the thermodynamic limit by weak lower semicontinuity, then the supremum. This proves Eq.~\eqref{tight}.

\section{Why the criterion is pointwise}\label{compact}
The terms of degree four in the occupation cancel in the spin algebra of Eq.~\eqref{HB}. In particular $2S=b(W_3,W_4)I+(2-\Tr W_3-\Tr W_4)M(W_2)$. A free leg remains in each tested monomial. Discrete dispersive estimates give a memory tail uniform on the Pauli set, and finite-lag truncations can be approximated by polynomials in finitely many Fourier coefficients (S02, Sec.~3; S03, Sec.~4). Thus $C_J$ is weakly sequentially continuous there for smooth $J$.

Necessity follows from bounded convergence in Eq.~\eqref{closure}. Conversely the indefinite collision integrals are uniformly Lipschitz for each test. Extract a common subsequence on a countable dense set, uniformly on compact time intervals. Vanishing of the remainder at every fixed endpoint then identifies a weak occupation limit at every such endpoint on that subsequence. The Pauli bound extends the limit to $L^2$ tests. Weak continuity passes the collision integral to the limit; boundedness and strong continuity of the collision map on the Pauli set turn the integral equation into the strong $L^2$ evolution. Uniqueness~\cite{LMS} identifies every subsequential limit. This compactness argument concerns the integral term; it never assumes uniform smallness of the connected remainder near zero.


\begin{thebibliography}{9}
\bibitem{F} M.~L.~R. F\"urst, J. Lukkarinen, P. Mei, and H. Spohn, J. Phys. A: Math. Theor. \textbf{46}, 485002 (2013), \href{https://arxiv.org/abs/1306.0934v2}{arXiv:1306.0934v2}, Eqs.~(9)--(18), (83)--(86) and Appendix A.
\bibitem{LMS} J. Lukkarinen, P. Mei, and H. Spohn, Commun. Pure Appl. Math. \textbf{68}, 758 (2015), \href{https://arxiv.org/abs/1212.2575v2}{arXiv:1212.2575v2}.
\bibitem{L} J. Lukkarinen, \emph{Kinetic theory and thermalization of weakly interacting fermions}, \href{https://arxiv.org/abs/1712.06290}{arXiv:1712.06290} (2017).
\bibitem{NSY} B. Nachtergaele, R. Sims, and A. Young, Contemp. Math. \textbf{717}, 93 (2018), \href{https://arxiv.org/abs/1705.08553v3}{arXiv:1705.08553v3}, Theorem 3.1.
\bibitem{Bar} R.~A. Barankov, L.~S. Levitov, and B.~Z. Spivak, Phys. Rev. Lett. \textbf{93}, 160401 (2004), \href{https://arxiv.org/abs/cond-mat/0312053}{arXiv:cond-mat/0312053}.
\bibitem{Yuz} E.~A. Yuzbashyan and O. Tsyplyatyev, Phys. Rev. B \textbf{79}, 132504 (2009), \href{https://arxiv.org/abs/0712.4280v4}{arXiv:0712.4280v4}.
\bibitem{TorchbearerWen2026} J.~Wen, M.~Liu, and C.-K.~Duan, \emph{Autonomous theoretical research with persistent memory and blinded verification}, Zenodo, v1.1.0, \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333} (2026).
\end{thebibliography}
\end{document}